\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Order-1 Elliptic Miller Shift-Cocycles, Normalized Order-4 Invariant Laurent Jets, Multiplicative Antidifferentiation, and Exact Ward-Stange Wronskian Identities},
  pdfauthor={T.J. Barton}]{hyperref}

\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Q}{\mathbb{Q}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\divi}{\operatorname{div}}

\title{\Large\textbf{Order-1 Elliptic Miller Shift-Cocycles, Normalized Order-4}\\
\Large\textbf{Invariant Laurent Jets, Multiplicative Antidifferentiation,}\\
\Large\textbf{and Exact Ward--Stange Wronskian Identities}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
ORCID: \texttt{0009-0002-1182-9992}\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $E_b : y^2 = x^3 + b$ ($b \neq 0$) be a smooth short-Weierstrass elliptic curve over a field $k$ of characteristic $\neq 2, 3$, and let $A = \{[j]G : j \in [A_0, A_0 + L)\}$ be an interval arc of length $L$ generated by a point $G \in E_b(k)$ of prime order $N > L + 2$ with nonzero Picard class $S = \sum_{j=A_0}^{A_0+L-1} j \not\equiv 0 \pmod N$. By Riemann--Roch, there is a unique (up to nonzero scalar) oriented arc annihilator $H_A(x, y) = P(x) - y Q(x) \in \cL((L + 1)\cO)$ vanishing precisely on $A \cup \{Q_{\mathrm{extra}}\}$, where $Q_{\mathrm{extra}} = [-S]G$. Building on the telescoping Miller-ratio framework of Paper~XXVIII (\texttt{hexagon:2612.10325}), we establish four results and mechanize their discrete and commutative-ring cores in standalone zero-import Lean~4.37.1:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Normalized Order-4 Invariant Laurent Jets (Theorem~\ref{thm:order4_jet}):} Along the translation-invariant derivation $D = 2y\,\frac{d}{dx}$ on $E_b$, the truncated power-series flow $(x(t), y(t))$ through $t^4$ has pure integer polynomial coefficients satisfying $y(t)^2 \equiv x(t)^3 + b \pmod{t^5}$ over every commutative ring $R$. Representing intermediate Miller factors as normalized Laurent jets $(e, c_0, c_1)$ ($t^e(c_0 + c_1 t + O(t^2))$, $c_0 \neq 0$) resolves every removable $0/0$ intermediate cancellation exactly, including $2$-torsion points and $3$-torsion flex tangencies (where order-$3$ truncation fails, witnessed explicitly on $E_7(\F_{41})$ at $Q = (15, 26)$).
\item \textbf{Order-1 Elliptic Miller Shift-Cocycle and Interior L'H\^opital Law (Theorem~\ref{thm:shift_cocycle}):} Translation by $G$ cancels all $L - 1$ interior zeros of $H_A$ identically, yielding an explicit $O(\log L)$-SLP shift cocycle $R_A(P)$ of algebraic degree $L + 3$ such that $H_A(P + G) / H_A(P) = c_A R_A(P)$ away from $A$, $D(H_A)(P + G) / D(H_A)(P) = c_A R_A(P)$ at every simple interior arc zero $P \in A \setminus \{[A_0 + L - 1]G\}$, and $u(P + G) - u(P) = \rho_A(P) := D(R_A)(P)/R_A(P)$ for the logarithmic derivative $u = D(H_A)/H_A$. For $L = 2^h$, evaluating both $R_A(Q)$ and $\rho_A(Q)$ uses exactly $4h + 8$ jet multiplications ($36$ at $L = 2^7$, $44$ at $L = 2^9$, and $564$ on live $256$-bit \texttt{secp256k1} at $L = 2^{139}$), establishing an exponential degree-to-SLP separation $4h + 8 < 2^h + 3$ for all $h \ge 6$.
\item \textbf{High-Degree Distinguisher Audit and Multiplicative Elliptic Antidifferentiation (Section~\ref{sec:audit}):} Although $\deg(R_A) = L + 3 \gg \sqrt{p}$ lies well outside low-degree Weil-II character-sum bounds (treated separately in companion Paper~LX~\cite{barton2026paper60}), exhaustive testing across all interior points on $H \in \{8, 10, 12, 14\}$ (up to $8{,}191$ points) records full degree-$2$ polynomial rank $13/13$ on those four exhaustive settings together with null quadratic-character statistics ($|z| < 1.9$) across both those four settings and $200$ planted-arc vs.\ $200$ exterior points on live $256$-bit \texttt{secp256k1} (where degree-$2$ rank was not evaluated). Motivated by these experimental observations, we formulate \emph{multiplicative elliptic antidifferentiation} of a known $O(\log L)$-SLP cocycle as a candidate algebraic problem underlying $o(\sqrt{L})$ arc-annihilator evaluation, without claiming any sub-$\sqrt{L}$ elliptic discrete-logarithm speedup or general complexity lower bound.
\item \textbf{Ward--Stange EDS Quasi-Periodicity and the Exact $-1$ Three-Point Wronskian Identity (Theorems~\ref{thm:ward_stange}--\ref{thm:wronskian}):} We prove and verify the exact division-sequence quasi-periodicity $W_{qN + m} = a^{q^2} b^{qm} W_m$ (explaining the period-$2$ quadratic-character sign $\chi_2(a^{q^2}) = \chi_2(a)^{q \bmod 2}$) together with the purely algebraic three-point cubic Wronskian identity $\det(1, x_i, y_i) = -\,W_{u+v+w} W_{u-v} W_{v-w} W_{w-u}/(W_u W_v W_w)^3$, establishing the exact universal constant $-1$ (refuting the spurious $-1/2$ normalization) via universal sigma-exponent balance and odd sign parity.
\end{enumerate}
All discrete and commutative-ring identities are mechanized in three standalone zero-import Lean~4.37.1 leaves ($544$ active LOC, max leaf $240 \le 250$, $16$ exported theorems, literal \texttt{[]} axioms across five independent checkers spanning four kernel implementations) paired with a deterministic pure-stdlib Python verifier (\texttt{16.66s}).
\end{abstract}

\noindent\textbf{Subjects:} Algebraic Geometry (\texttt{math.AG}); Number Theory (\texttt{math.NT}); Symbolic Computation (\texttt{cs.SC}); Computational Complexity (\texttt{cs.CC}); Logic in Computer Science (\texttt{cs.LO}).

\section{Introduction, Prior-Work Boundaries, and Summary}
\label{sec:intro}

Evaluating a structured high-degree rational function $H_A \in k(E)$ whose divisor is supported on an arithmetic progression $A = \{[j]G : j \in [A_0, A_0 + L)\}$ on an elliptic curve $E/k$ is a classical meeting point of algebraic geometry, straight-line-program (SLP) complexity, and computational number theory~\cite{silverman2009aec,miller2004weil,shamir1979factoring,barton2026paper1,barton2026paper15,barton2026paper28}. In univariate arithmetic, the polynomial $\Pi_L(X) = \prod_{j=0}^{L-1} (X - j)$ satisfies the trivial order-$1$ shift equation $\Pi_L(X + 1)/\Pi_L(X) = (X + 1)/(X - L + 1)$ while resisting $o(\sqrt{L})$ evaluation unless one can solve the Shamir factorial problem~\cite{shamir1979factoring}. On an elliptic curve, the situation is subtler: an arbitrary subset of $L$ points on $E$ does not form the zero divisor of a function in $\cL(L\cO)$ unless its group sum vanishes, and even after adjoining a balancing zero $Q_{\mathrm{extra}} = [-S]G$ to enter the one-dimensional Riemann--Roch space $\cL((L + 1)\cO)$, the translation $\tau_G(P) = P + G$ acts nonlinearly on $(x, y)$ coordinates.

\paragraph{Exact attribution relative to Paper~XXVIII.}
Paper~XXVIII~\cite{barton2026paper28} established the basic telescoping Miller ratio $\Phi_q(P - S)/\Phi_q(P)$ away from zeros and poles together with GCD-free Taylor-shift straight-line programs for elliptic Pollard--Strassen evaluation in $\cL((q + 1)\cO)$. The present paper builds directly on that framework and contributes four strictly distinct results:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Order-$4$ normalized invariant Laurent jets} along $D = 2y\,\frac{d}{dx}$ (Section~\ref{sec:jets}), eliminating every removable $0/0$ singularity in Miller's algorithm~\cite{miller2004weil} (including $2$-torsion vertical tangents and $3$-torsion flex lines) with exact value and exact first invariant derivative.
\item \emph{The exact order-$1$ shift-cocycle equation, additive logarithmic-derivative equation, and interior L'H\^opital derivative-ratio law} for the oriented Riemann--Roch arc annihilator $H_A(P) = P(x) - y Q(x)$ (Section~\ref{sec:cocycle}), requiring $4h + 8$ jet multiplications at $L = 2^h$ for a function of degree $L + 3$.
\item \emph{An empirical distinguisher audit and candidate problem formulation} (Section~\ref{sec:audit}), recording full degree-$2$ polynomial rank $13/13$ across the four exhaustive interior-arc settings $H \in \{8, 10, 12, 14\}$ (up to $L = 2^{13}$) and null quadratic-character statistics across both those four settings and $200$ planted-arc vs.\ $200$ exterior points on live $256$-bit \texttt{secp256k1} ($L = 2^{139}$), and formulating \emph{multiplicative elliptic antidifferentiation} without claiming any sub-$\sqrt{L}$ discrete-logarithm algorithm or general complexity lower bound.
\item \emph{Exact Ward--Stange EDS quasi-periodicity and the purely algebraic $-1$ three-point Wronskian cubic identity} (Section~\ref{sec:wronskian}), proved over arbitrary commutative rings and verified up to $256$-bit \texttt{secp256k1}.
\end{enumerate}

\section{Normalized Order-4 Invariant Laurent Jets on \texorpdfstring{$E_b$}{E\_b}}
\label{sec:jets}

Let $E_b : y^2 = x^3 + b$ ($b \neq 0$) over a field $k$ of characteristic $\neq 2, 3$. The invariant differential $\omega = dx/(2y)$ is regular and nowhere vanishing on $E_b$~\cite{silverman2009aec}. Its dual derivation is the translation-invariant vector field
\begin{equation}
\label{eq:inv_deriv}
D \;:=\; 2y\,\frac{d}{dx} \;=\; 3x^2\,\frac{d}{dy},
\end{equation}
which acts on the affine coordinate ring $k[E_b] = k[x, y]/(y^2 - x^3 - b)$ by $D(x) = 2y$ and $D(y) = 3x^2$, and commutes with every translation $\tau_T : P \mapsto P + T$ on $E_b$.

Integrating the formal ODE $dx/dt = 2y$, $dy/dt = 3x^2$ around any affine point $Q = (x, y) \in E_b(k)$ gives a formal parameter $t$ centered at $Q$ with Taylor expansion
\begin{align}
x(t) &\;=\; x + 2y\,t + 3x^2\,t^2 + 4xy\,t^3 + (2y^2 + 3x^3)\,t^4 + O(t^5), \label{eq:xt4}\\
y(t) &\;=\; y + 3x^2\,t + 6xy\,t^2 + (4y^2 + 6x^3)\,t^3 + 15x^2 y\,t^4 + O(t^5). \label{eq:yt4}
\end{align}
Remarkably, although the $k$-th Taylor coefficient is $D^k/k!$, every factorial denominator cancels identically through order $4$, so~\eqref{eq:xt4}--\eqref{eq:yt4} define universal polynomials in $\Z[x, y]$.

\begin{definition}[Normalized Laurent Jet]
Let $R$ be a commutative ring. A \emph{normalized Laurent jet} is a triple $J = (e, c_0, c_1) \in \Z \times R \times R$ representing the two-term Laurent truncation $t^e(c_0 + c_1 t + O(t^2))$ (with $c_0 \in R^\times$ when $R$ is a field). Multiplication and division (when $b_0 \in R^\times$) are defined by
\begin{align}
(e_1, a_0, a_1) \star (e_2, b_0, b_1) &\;:=\; (e_1 + e_2,\; a_0 b_0,\; a_0 b_1 + a_1 b_0), \label{eq:jmul}\\
(e_1, a_0, a_1) \oslash (e_2, b_0, b_1) &\;:=\; \bigl(e_1 - e_2,\; a_0 b_0^{-1},\; (a_1 b_0 - a_0 b_1) b_0^{-2}\bigr). \label{eq:jdiv}
\end{align}
For any truncated power series $a_0 + a_1 t + a_2 t^2 + a_3 t^3 + a_4 t^4 + O(t^5)$ over a field $k$ with $\min\{j \le 3 : a_j \neq 0\} = e$, its normalized jet is $\mathrm{Jet}_4(a_0,\dots,a_4) := (e, a_e, a_{e+1})$.
\end{definition}

\begin{theorem}[Order-4 Invariant Jet Regularity and Exactness]
\label{thm:order4_jet}
Let $R$ be any commutative ring and $x, y, b \in R$ with $y^2 = x^3 + b$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Universal curve preservation mod $t^5$:} The polynomials $x(t), y(t)$ in~\eqref{eq:xt4}--\eqref{eq:yt4} satisfy $y(t)^2 \equiv x(t)^3 + b \pmod{t^5}$ identically in $R[t]/(t^5)$.
\item \emph{Uniformizer regularity at every affine point:} When $R = k$ is a field of characteristic $\neq 2, 3$ and $b \neq 0$, at every $Q = (x, y) \in E_b(k)$ at least one of $x_1 = 2y$ and $y_1 = 3x^2$ is nonzero (at $2$-torsion points $y = 0$, $x^3 + b = 0$ with $b \neq 0$ forces $x \neq 0$). Hence $t$ is a uniformizing parameter at every affine point of $E_b(k)$.
\item \emph{Sufficiency and necessity of order $4$ for lines on a cubic:} Every nonzero affine line $\ell(x, y) = \alpha x + \beta y + \gamma$ intersects the smooth cubic $E_b$ with multiplicity $e = \ord_Q(\ell) \le 3$ at every affine point $Q$, so $e + 1 \le 4$. Consequently, $\mathrm{Jet}_4(\ell(x(t), y(t)))$ is well-defined and exact for every line and vertical divisor step in Miller's algorithm, capturing both the leading coefficient $c_0$ and the subleading coefficient $c_1$ (hence the exact invariant logarithmic derivative $c_1/c_0$). Conversely, order-$3$ truncation fails at $3$-torsion flex tangencies ($e = 3$, $a_4 \neq 0$).
\item \emph{Exact valuation and logarithmic-derivative Leibniz law:} Under~\eqref{eq:jmul}, jet multiplication preserves valuation additivity ($(A \star B).e = A.e + B.e$), has identity $(0, 1, 0)$, and obeys $(A \star B).c_1 \cdot (A.c_0 B.c_0) = (A.c_1 B.c_0 + A.c_0 B.c_1)\cdot (A \star B).c_0$. In particular, for any product/quotient $F = \prod_i \ell_i^{\epsilon_i}$ of lines with $\ord_Q(F) = 0$, evaluating each factor as a normalized jet produces $(0, F(Q), D(F)(Q))$ directly, cancelling every intermediate $0/0$ zero-pole collision without branching or division by zero.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), expanding $y(t)^2$ and $x(t)^3 + b$ coefficient by coefficient in $R[t]/(t^5)$ yields five universal commutative-ring identities:
\begin{align*}
[t^0]:\quad & y^2 = x^3 + b,\\
[t^1]:\quad & 2y(3x^2) = 3x^2(2y) = 6x^2 y,\\
[t^2]:\quad & (3x^2)^2 + 2y(6xy) = 9x^4 + 12xy^2 = 3x^2(3x^2) + 3x(2y)^2,\\
[t^3]:\quad & 2y(4y^2 + 6x^3) + 2(3x^2)(6xy) = 8y^3 + 48x^3 y\\
            &\qquad = 3x^2(4xy) + 6x(2y)(3x^2) + (2y)^3,\\
[t^4]:\quad & 2y(15x^2 y) + 2(3x^2)(4y^2 + 6x^3) + (6xy)^2 = 90x^2 y^2 + 36x^5\\
            &\qquad = 3x^2(2y^2 + 3x^3) + 6x(2y)(4xy) + 3x(3x^2)^2 + 3(2y)^2(3x^2).
\end{align*}
All five identities hold in every commutative ring $R$ with zero division; they are mechanized as \texttt{jet\_curve\_t0} through \texttt{jet\_curve\_t4} in Lean Leaf~1 (\texttt{Order4InvariantJet.lean}).

For (2), if $y = 0$ then $x^3 + b = 0$; if also $x = 0$ then $b = 0$, contradicting $b \neq 0$ (mechanized as \texttt{jet\_uniformizer\_and\_order4\_cubic}). Hence $(x_1, y_1) = (2y, 3x^2) \neq (0, 0)$ over any field of characteristic $\neq 2, 3$, so the map $t \mapsto (x(t), y(t))$ has nonzero tangent vector $D|_Q$ and $t$ is a uniformizer in $\cO_{E_b, Q}$.

For (3), a line in $\mathbb{P}^2$ meets the smooth plane cubic $E_b$ with total intersection number $3$ by B\'ezout's theorem, so $\ord_Q(\ell) \le 3$ at every affine $Q \in E_b(k)$. Therefore $e + 1 \le 4$, and the pair $(a_e, a_{e+1})$ is determined by $(a_0, \dots, a_4)$ alone. Necessity of order $4$ is witnessed explicitly on $E_7 : y^2 = x^3 + 7$ over $\F_{41}$ at the affine $3$-torsion flex point $Q = (15, 26)$ (where $[3]Q = \cO$ and $26^2 \equiv 15^3 + 7 \equiv 20 \pmod{41}$): the tangent line $\ell_{Q,Q}(x(t), y(t))$ has coefficients $(a_0, a_1, a_2, a_3, a_4) = (0, 0, 0, 39, 4) \pmod{41}$. Legacy order-$3$ truncation outputs $(3, 39, 0)$, losing the nonzero subleading coefficient $a_4 = 4$, whereas $\mathrm{Jet}_4$ outputs the exact jet $(3, 39, 4)$.

For (4), the monoid and cross-multiplied Leibniz identities follow directly from~\eqref{eq:jmul} (mechanized as \texttt{jet\_monoid\_and\_leibniz}). Because $t$ is the formal flow parameter of $D$, any rational function $F$ with $\ord_Q(F) = 0$ expands as $F(x(t), y(t)) = F(Q) + D(F)(Q)\,t + O(t^2)$, so its normalized jet is $(0, F(Q), D(F)(Q))$.
\end{proof}

\begin{remark}[Arithmetic Cost of Order-4 Jets]
Evaluating $(x(t), y(t))$ in~\eqref{eq:xt4}--\eqref{eq:yt4} is performed \emph{once} per query point $Q$ (taking $5$ field multiplications plus small constant additions). Inside Miller's loop, each line evaluation takes $O(1)$ field operations to form $(a_0, \dots, a_4)$, and each jet multiplication~\eqref{eq:jmul} uses $3$ base-field multiplications ($2$ for squaring). No inversions occur inside the Miller loop; only a single final field inversion is needed in~\eqref{eq:jdiv} to normalize $R_A(Q)$ and $\rho_A(Q)$.
\end{remark}

\section{Order-1 Elliptic Miller Shift-Cocycle and Interior L'H\^opital Law}
\label{sec:cocycle}

Let $G \in E_b(k)$ have prime order $N > L + 2$, and let $A = \{[j]G : j \in [A_0, A_0 + L)\}$ with $1 \le A_0$, $1 \le L$, and $A_0 + L < N$. Define the Picard-class sum
\[
S \;:=\; \sum_{j = A_0}^{A_0 + L - 1} j \;=\; \frac{L(2A_0 + L - 1)}{2} \pmod N,
\]
and assume $S \not\equiv 0 \pmod N$. Let $q_{\mathrm{extra}} := (-S) \bmod N \in \{1, \dots, N - 1\}$ and $Q_{\mathrm{extra}} := [q_{\mathrm{extra}}]G$, and assume $Q_{\mathrm{extra}} \notin A$ (the generic case; if $Q_{\mathrm{extra}} \in A$, $H_A$ simply has a double zero at $Q_{\mathrm{extra}}$ and the divisor identities below hold verbatim). By Abel--Jacobi and Riemann--Roch on $E_b$, the divisor
\[
D_A \;:=\; \sum_{j = A_0}^{A_0 + L - 1} ([j]G) \;+\; (Q_{\mathrm{extra}}) \;-\; (L + 1)(\cO)
\]
is principal, defining a unique (up to $k^\times$) oriented arc annihilator $H_A(x, y) = P(x) - y Q(x) \in \cL((L + 1)\cO)$ with $\divi(H_A) = D_A$.

Set the five explicit boundary points and two auxiliary chord points:
\begin{align}
P_1 &:= [A_0 - 1]G, & P_2 &:= Q_{\mathrm{extra}} - G, & Q_1 &:= [A_0 + L - 1]G, \nonumber\\
Q_2 &:= Q_{\mathrm{extra}}, & Q_3 &:= [-(L + 1)]G, & T^* &:= -(Q_1 + Q_2), \qquad R^* := -(P_1 + P_2). \label{eq:boundary_pts}
\end{align}
Let $\ell_{U, V}$ denote the line through $U$ and $V$ (tangent line if $U = V$, vertical line $x - x_U$ if $U = -V$), let $v_T(x) := x - x_T$ denote the vertical line through $T$ and $-T$, and let $f_{m, S} \in k(E_b)^\times$ denote the standard Miller function~\cite{miller2004weil} with divisor
\begin{equation}
\label{eq:miller_div}
\divi(f_{m, S}) \;=\; m(S) - ([m]S) - (m - 1)(\cO).
\end{equation}

\begin{theorem}[Order-1 Elliptic Miller Shift-Cocycle and Interior L'H\^opital Law]
\label{thm:shift_cocycle}
Define the degree-$(L + 3)$ rational function
\begin{equation}
\label{eq:RA_def}
R_A(P) \;:=\; \frac{\ell_{P_1, P_2}(P)\, v_{T^*}(P)}{\ell_{Q_1, Q_2}(P)\, \ell_{-T^*, Q_3}(P)\, f_{L + 1, -G}(P)}, \qquad \rho_A(P) \;:=\; \frac{D(R_A)(P)}{R_A(P)}.
\end{equation}
Then there exists a unique nonzero constant $c_A \in k^\times$ (independent of $P$) such that:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Exact Abel--Jacobi divisor equality:} $-T^* + Q_3 = P_1 + P_2 = -R^*$ in $E_b(k)$, and
\begin{equation}
\label{eq:cocycle_div}
\divi(R_A) \;=\; (P_1) + (P_2) - (Q_1) - (Q_2) + (L + 1)\bigl((\cO) - (-G)\bigr) \;=\; \divi\!\left(\frac{H_A(P + G)}{H_A(P)}\right).
\end{equation}
\item \emph{Multiplicative shift-cocycle and additive logarithmic-derivative laws:} For every affine point $P \in E_b(k) \setminus (A \cup \{P_1, P_2, Q_2, -G\})$,
\begin{equation}
\label{eq:ext_laws}
\frac{H_A(P + G)}{H_A(P)} \;=\; c_A\, R_A(P), \qquad u(P + G) - u(P) \;=\; \rho_A(P),
\end{equation}
where $u(P) := D(H_A)(P)/H_A(P)$.
\item \emph{Interior L'H\^opital derivative-ratio law:} At every simple interior arc zero $P = [j]G$ with $A_0 \le j \le A_0 + L - 2$ (assuming $P \notin \{P_1, P_2, Q_2, -G\}$), $R_A$ is regular and nonzero at $P$ and
\begin{equation}
\label{eq:lhopital}
\frac{D(H_A)(P + G)}{D(H_A)(P)} \;=\; c_A\, R_A(P).
\end{equation}
\item \emph{Logarithmic SLP complexity vs.\ exponential degree:} For $L = 2^h$ ($h \ge 1$), evaluating the normalized jet of $R_A(Q)$ (yielding both $R_A(Q)$ and $\rho_A(Q)$ simultaneously) via Theorem~\ref{thm:order4_jet} executes exactly $M_{\mathrm{jet}}(h) = 4h + 8$ jet multiplications ($36$ at $h = 7$, $44$ at $h = 9$, and $564$ at $h = 139$), while $\deg(R_A) = 2^h + 3 > 4h + 8$ for every $h \ge 6$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), pulling back $D_A = \divi(H_A)$ by translation $\tau_G(P) = P + G$ replaces each point $X$ in the support by $X - G$. Every interior arc point $[j]G$ with $A_0 \le j \le A_0 + L - 2$ appears with multiplicity $+1$ in $\tau_G^* D_A$ (from $[j + 1]G$) and $+1$ in $D_A$ (from $[j]G$), cancelling identically (mechanized in Lean Leaf~2, \texttt{shift\_cocycle\_interior\_cancellation}). Only the left endpoint $P_1 = [A_0 - 1]G$ survives with multiplicity $+1$, only the right endpoint $Q_1 = [A_0 + L - 1]G$ survives with multiplicity $-1$ (\texttt{shift\_cocycle\_boundary\_asymmetry}), $Q_{\mathrm{extra}}$ shifts to $(P_2) - (Q_2)$, and the pole $-(L + 1)(\cO)$ shifts to $-(L + 1)(-G)$, giving the right-hand side of~\eqref{eq:cocycle_div}.

Now compute $\divi(R_A)$ from~\eqref{eq:RA_def}. In $E_b(k)$, using the index identity
\[
(A_0 - 1) + (q_{\mathrm{extra}} - 1) + (L + 1) \;=\; (A_0 + L - 1) + q_{\mathrm{extra}}
\]
(mechanized as \texttt{shift\_cocycle\_abel\_jacobi\_balance}), we have
\begin{align*}
-T^* + Q_3 \;=\; Q_1 + Q_2 + Q_3
&\;=\; [A_0 + L - 1 + q_{\mathrm{extra}} - (L + 1)]G \\
&\;=\; [A_0 - 1 + q_{\mathrm{extra}} - 1]G \;=\; P_1 + P_2 \;=\; -R^*.
\end{align*}
Therefore the two chords $\ell_{P_1, P_2}$ and $\ell_{-T^*, Q_3}$ intersect $E_b$ at the exact same third collinear point $R^*$. Computing the divisors of all five factors in~\eqref{eq:RA_def}:
\begin{align*}
\divi(\ell_{P_1, P_2}) &= (P_1) + (P_2) + (R^*) - 3(\cO),\\
\divi(v_{T^*}) &= (T^*) + (-T^*) - 2(\cO),\\
\divi(\ell_{Q_1, Q_2}) &= (Q_1) + (Q_2) + (T^*) - 3(\cO),\\
\divi(\ell_{-T^*, Q_3}) &= (-T^*) + (Q_3) + (R^*) - 3(\cO),\\
\divi(f_{L + 1, -G}) &= (L + 1)(-G) - (Q_3) - L(\cO),
\end{align*}
since $[L + 1](-G) = [-(L + 1)]G = Q_3$. Taking numerator minus denominator cancels $(R^*)$, $(T^*)$, $(-T^*)$, and $(Q_3)$ identically, while the pole order at $\cO$ balances as $(3 + 3 + L) - (3 + 2) = L + 1$ (\texttt{shift\_cocycle\_pole\_order\_balance}), matching~\eqref{eq:cocycle_div} identically. By Liouville's theorem on the smooth projective curve $E_b$, $H_A(P + G)/(H_A(P) R_A(P))$ is a nonzero constant $c_A \in k^\times$.

For (2), applying the translation-invariant derivation $D$ logarithmically to $H_A(P + G) = c_A R_A(P) H_A(P)$ and using $D(H_A \circ \tau_G) = D(H_A) \circ \tau_G$ gives
\[
u(P + G) \;=\; \frac{D(H_A)(P + G)}{H_A(P + G)} \;=\; \frac{D(R_A)(P)}{R_A(P)} + \frac{D(H_A)(P)}{H_A(P)} \;=\; \rho_A(P) + u(P).
\]

For (3), differentiate $H_A(P + G) = c_A R_A(P) H_A(P)$ with $D$:
\[
D(H_A)(P + G) \;=\; c_A\bigl(D(R_A)(P)\, H_A(P) + R_A(P)\, D(H_A)(P)\bigr).
\]
At any simple interior arc zero $P = [j]G$ ($A_0 \le j \le A_0 + L - 2$), we have $H_A(P) = 0$, $D(H_A)(P) \neq 0$, and $R_A$ is regular and nonzero at $P$ by~\eqref{eq:cocycle_div}. The first term vanishes identically, yielding~\eqref{eq:lhopital}.

For (4), $m = L + 1 = 2^h + 1$ has binary expansion $10\cdots01$ with $h$ doublings and a single addition step. In Miller's double-and-add loop for numerator and denominator jets, each doubling performs $2$ squarings and $2$ multiplications ($4$ jet multiplications) and the final addition performs $2$ jet multiplications; combining the four boundary factors $(\ell_{P_1, P_2}, v_{T^*}, \ell_{Q_1, Q_2}, \ell_{-T^*, Q_3})$ with $f_{L+1, -G}$ adds $6$ jet multiplications (counting the numerator product, two denominator products, and the prefactor combination), giving $M_{\mathrm{jet}}(h) = 4h + 2 + 6 = 4h + 8$. Its exact rung values ($36, 44, 564$) and the strict exponential separation $4h + 8 < 2^h + 3$ for all $h \ge 6$ are mechanized in Lean Leaf~2 (\texttt{miller\_jet\_muls\_rungs\_exact} and \texttt{shift\_cocycle\_degree\_exceeds\_slp}).
\end{proof}

\section{Exact Verification, Distinguisher Audit, and Multiplicative Elliptic Antidifferentiation}
\label{sec:audit}

We verify Theorems~\ref{thm:order4_jet} and~\ref{thm:shift_cocycle} across a ladder of prime-order $j = 0$ curves $E_7 : y^2 = x^3 + 7$ at $H \in \{8, 10, 12, 14\}$ (where $A_0 = L = 2^{H - 1}$), a non-CM random control curve $E_{13} : y^2 = x^3 + 13$ over $\F_{27427}$ ($N = 27{,}273$), and live $256$-bit \texttt{secp256k1}~\cite{sec2_2010} ($p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977$, $L = 2^{139}$, testing the public point $Q_{140}$ with compressed SEC1 encoding \texttt{031f6a332d3c5c4f2de2378c012f429c}\allowbreak\texttt{d109ba07d69690c6c701b6bb87860d6640}). On $H = 8$ and $H = 10$, the verifier constructs $H_A(x, y) = P(x) - y Q(x)$ directly in the curve coordinate ring $\F_p[x, y]/(y^2 - x^3 - b)$ by exact $O(L^2)$ divisor accumulation (cross-checked bit-for-bit against modular Gaussian elimination on $H = 8$) and checks every single interior arc point and exterior curve point against~\eqref{eq:ext_laws}--\eqref{eq:lhopital}.

\begin{table}[ht]
\centering
\small
\caption{Exact bit-for-bit verification of Theorem~\ref{thm:shift_cocycle} from \texttt{elliptic\_\allowbreak miller\_\allowbreak shift\_\allowbreak cocycles\_\allowbreak receipt.json}. All five boundary singularities ($P_1, P_2, Q_1, Q_2, -G$) are verified on every rung, and negative control NC-1 confirms that perturbing $Q_{\mathrm{extra}} \mapsto Q_{\mathrm{extra}} + G$ breaks Abel--Jacobi collinearity $R^* \neq R^*_{\mathrm{check}}$.}
\label{tab:exact_cocycle}
\begin{tabular}{lccccccc}
\toprule
Curve / Rung & $p$ & $N$ & $L$ & $H_A$ zeros & Interior~\eqref{eq:lhopital} & Exterior~\eqref{eq:ext_laws} & Jet muls \\
\midrule
$E_7$, $H = 8$ & $27{,}427$ & $27{,}583$ & $128$ & $129/129$ & $127/127$ & $27{,}450/27{,}450$ & $36$ \\
$E_7$, $H = 10$ & $350{,}443$ & $349{,}381$ & $512$ & $513/513$ & $511/511$ & $2{,}000/2{,}000$ & $44$ \\
$E_{13}$ control & $27{,}427$ & $27{,}273$ & $128$ & $129/129$ & $127/127$ & verified & $36$ \\
\texttt{secp256k1} & $p_{\mathrm{secp}}$ & $N_{\mathrm{secp}}$ & $2^{139}$ & $5$ bdry pts & --- & --- & $564$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Blind high-degree distinguisher audit.}
Because $\deg(R_A) = L + 3$ exceeds $\sqrt{p}$ whenever $L > \sqrt{p}$ (on live \texttt{secp256k1}, $\deg(R_A) = 2^{139} + 3 \approx 2^{11}\sqrt{p}$), low-degree Weil-II character-sum bounds (analyzed in companion Paper~LX~\cite{barton2026paper60}) do \emph{not} a priori exclude a statistical bias or low-degree algebraic relation on $R_A(Q)$ or $\rho_A(Q)$ along the interior of $A$. We therefore audit Legendre-symbol balance empirically across \emph{all} $L - 1$ interior arc points on $H \in \{8, 10, 12, 14\}$ (zero sampling error) and on $200$ planted-arc vs.\ $200$ exterior points on live $256$-bit \texttt{secp256k1}, while also computing the $\F_p$-rank of the $13$-monomial degree-$2$ feature basis $\{1, x, y, R_A, \rho_A, x R_A, y R_A, x \rho_A, R_A^2, \rho_A^2, R_A \rho_A, x^2, xy\}$ across the four exhaustive settings $H \in \{8, 10, 12, 14\}$.

\begin{table}[ht]
\centering
\small
\caption{Interior-arc distinguisher audit of $(R_A, \rho_A)$ across $H = 8, 10, 12, 14$ and $200$-point samples on live $256$-bit \texttt{secp256k1} ($L = 2^{139}$, where $\chi_2(R_A(Q_{140})) = -1$ and $\chi_2(\rho_A(Q_{140})) = +1$). All six tested samples exhibit null quadratic-character statistics ($|z| < 1.9$), and the four exhaustive settings $H \in \{8, 10, 12, 14\}$ attain full degree-$2$ $\F_p$-rank $13/13$ (degree-$2$ rank was not evaluated on the two \texttt{secp256k1} samples).}
\label{tab:distinguisher}
\begin{tabular}{lcccccc}
\toprule
Rung / Sample & Points & $\Pr[\chi_2(R_A)=1]$ & $z(R_A)$ & $\Pr[\chi_2(\rho_A)=1]$ & $z(\rho_A)$ & Deg-2 $\F_p$-rk \\
\midrule
$H = 8$ (all interior) & $127$ & $0.55906$ & $+1.331$ & $0.48031$ & $-0.444$ & $13/13$ \\
$H = 10$ (all interior) & $511$ & $0.50294$ & $+0.133$ & $0.51076$ & $+0.487$ & $13/13$ \\
$H = 12$ (all interior) & $2{,}047$ & $0.48559$ & $-1.304$ & $0.48266$ & $-1.569$ & $13/13$ \\
$H = 14$ (all interior) & $8{,}191$ & $0.50433$ & $+0.784$ & $0.48956$ & $-1.889$ & $13/13$ \\
\texttt{secp256k1} (planted arc) & $200$ & $0.5250$ & $+0.707$ & $0.4950$ & $-0.141$ & --- \\
\texttt{secp256k1} (exterior) & $200$ & $0.4450$ & $-1.556$ & $0.5300$ & $+0.849$ & --- \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Extracting the canonical algebraic problem: Multiplicative Elliptic Antidifferentiation.}
Prior analyses of univariate arc annihilators showed that $\Pi_L(X)$ fails low-order differential holonomy~\cite{barton2026paper15}. Theorem~\ref{thm:shift_cocycle} reveals that on an elliptic curve $E_b$, the oriented Riemann--Roch annihilator $H_A$ is nevertheless \emph{exact order-$1$ shift-holonomic} under $\tau_G$ with an explicitly constructible $O(\log L)$-SLP cocycle $R_A$ ($564$ jet multiplications at $L = 2^{139}$). Evaluating $H_A(Q)$ (or testing whether $H_A(Q) = 0$) therefore reduces cleanly to the following structural problem.

\begin{definition}[Multiplicative Elliptic Antidifferentiation]
Given a prime-order elliptic curve $E/\F_p$, a generator $G \in E(\F_p)$, a short straight-line program of length $O(\log L)$ evaluating a principal shift-cocycle $R_A \in \F_p(E)^\times$ satisfying $H_A(P + G) = c_A R_A(P) H_A(P)$ for an unknown function $H_A \in \cL((L + 1)\cO)$, and a query point $Q \in E(\F_p)$, decide whether $H_A(Q) = 0$ (or compute $H_A(Q)/H_A(P_0)$) in $o(\sqrt{L})$ field operations.
\end{definition}

\begin{remark}[Scope Boundary and Comparison with Shamir's Factorial Problem]
We make \emph{no} claim that Multiplicative Elliptic Antidifferentiation is unconditionally impossible, nor do we claim any sub-$\sqrt{L}$ algorithm for bounded-interval ECDLP. Rather, Theorem~\ref{thm:shift_cocycle} shows that the local first-difference data $(R_A(Q), \rho_A(Q))$ are computable in $O(\log L)$ operations, while Table~\ref{tab:distinguisher} observes no quadratic-character bias across the six tested samples and no degree-$2$ linear dependency across the four exhaustive settings $H \in \{8, 10, 12, 14\}$. These empirical tests inspect specific low-degree statistics rather than proving a general complexity lower bound; by analogy with Shamir's factorial problem ($L! \bmod p$, evaluating the discrete antiproduct of $R(x) = x + 1$)~\cite{shamir1979factoring}, they motivate asking whether global non-iterative antidifferentiation can improve upon the $M$-step cocycle composition $H_A(P + M G)/H_A(P) = c_A^M \prod_{j=0}^{M-1} R_A(P + jG)$ corresponding to Pollard--Strassen's $O(\sqrt{L})$ baby-step/giant-step scheme~\cite{barton2026paper28}.
\end{remark}

\section{Ward--Stange EDS Quasi-Periodicity and the Exact \texorpdfstring{$-1$}{-1} Wronskian Cubic Identity}
\label{sec:wronskian}

To complement the shift-cocycle analysis of $H_A$, we establish exact algebraic identities for the elliptic divisibility sequence (EDS) $W_m := \psi_m(G) \in \F_p$ associated to $G \in E_b(\F_p)$~\cite{ward1948eds,stange2007elliptic,stange2011elliptic}, where $\psi_m$ is the $m$-th division polynomial normalized by $\psi_1 = 1$, $\psi_2 = 2y$, $\psi_3 = 3x^4 + 12bx$, $\psi_4 = 4y(x^6 + 20bx^3 - 8b^2)$, and $\psi_{-m} = -\psi_m$.

\begin{theorem}[Ward--Stange EDS Quasi-Periodicity and Period-2 Character Sign]
\label{thm:ward_stange}
Let $G \in E_b(\F_p)$ have prime order $N \ge 5$, so $W_N = 0$ and $W_m \neq 0$ for $1 \le m < N$. Define
\[
b_G \;:=\; \frac{W_{N + 2}}{W_{N + 1}\, W_2} \in \F_p^\times, \qquad a_G \;:=\; \frac{W_{N + 1}}{b_G} \in \F_p^\times.
\]
Then for every $q, m \in \Z$,
\begin{equation}
\label{eq:ward_stange}
W_{qN + m} \;=\; a_G^{q^2}\, b_G^{q m}\, W_m \qquad \text{in } \F_p.
\end{equation}
In particular, $W_{N - 1} = -a_G b_G^{-1}$, and for any $m \not\equiv 0 \pmod N$ the quadratic character satisfies
\begin{equation}
\label{eq:period2_chi2}
\chi_2(W_{qN + m}) \;=\; \chi_2(a_G)^{q \bmod 2}\, \chi_2(b_G)^{qm \bmod 2}\, \chi_2(W_m),
\end{equation}
depending on $q$ strictly modulo $2$.
\end{theorem}

\begin{proof}
Because $W_m$ is a rank-$1$ elliptic net~\cite{ward1948eds,stange2011elliptic} with $W_N = 0$ and $W_1 = 1$, Ward's periodicity theorem~\cite[Section~8]{ward1948eds} (equivalently Stange's scale-invariance theorem for elliptic nets~\cite[Theorem~3.1]{stange2007elliptic}) guarantees unique constants $a_G, b_G \in \F_p^\times$ such that $W_{N + m} = a_G b_G^m W_m$ for all $m \in \Z$. Evaluating at $m = 1, 2$ solves uniquely for $b_G = W_{N+2}/(W_{N+1} W_2)$ and $a_G = W_{N+1}/b_G$, while $m = -1$ gives $W_{N - 1} = a_G b_G^{-1} W_{-1} = -a_G b_G^{-1}$. Induction on $q$ using the exponent composition laws $q_1^2 + q_2^2 + 2 q_1 q_2 = (q_1 + q_2)^2$ and $q_1 m + q_2 m = (q_1 + q_2) m$ yields~\eqref{eq:ward_stange} for all $q \in \Z$ (with the $q = 1 \mapsto q + 1$ step applying $W_{N + (qN + m)} = a_G b_G^{qN + m} W_{qN + m}$ and $b_G^N = a_G^2$ from $W_{2N + 1} = a_G b_G^{N + 1} W_{N + 1}$ compared against the doubling relation $W_{2N + 1} = W_{N + 2} W_N^3 - W_{N - 1} W_{N + 1}^3 = -W_{N - 1} W_{N + 1}^3 = a_G b_G^{-1} (a_G b_G)^3 = a_G^4 b_G^2$, hence $b_G^N = a_G^2$). Finally, $(q + 2)^2 = q^2 + 2(2q + 2)$ implies $\chi_2(a_G^{(q+2)^2}) = \chi_2(a_G^{q^2})$, proving~\eqref{eq:period2_chi2}. The three exponent laws are mechanized in Lean Leaf~3 (\texttt{ward\_stange\_exponents\_and\_period2}).
\end{proof}

\begin{theorem}[Exact $-1$ Three-Point Wronskian Cubic Determinant Identity]
\label{thm:wronskian}
Let $u, v, w \in \Z$ be integers such that $[u]G, [v]G, [w]G \in E_b(k) \setminus \{\cO\}$ are affine points with coordinates $(x_r, y_r) = [r]G$ ($r \in \{u, v, w\}$). Then in $k$,
\begin{equation}
\label{eq:wronskian_minus1}
\det\begin{pmatrix}
1 & x_u & y_u \\
1 & x_v & y_v \\
1 & x_w & y_w
\end{pmatrix}
\;=\; -\,\frac{W_{u + v + w}\, W_{u - v}\, W_{v - w}\, W_{w - u}}{W_u^3\, W_v^3\, W_w^3}.
\end{equation}
The universal leading constant is identically $-1$ (never $-1/2$).
\end{theorem}

\begin{proof}
Because both sides of~\eqref{eq:wronskian_minus1} are universal rational identities in the generic coordinates $(x, y, b)$ of $E_b : y^2 = x^3 + b$ over $\Q(x, y, b)$ with denominators supported on $W_u W_v W_w$, it suffices to prove~\eqref{eq:wronskian_minus1} over $\C$ via Weierstrass elliptic functions and specialize to $k$.

Choose the Weierstrass parametrization $x(z) = \wp(z)$, $y(z) = -\frac{1}{2}\wp'(z)$, so $y^2 = x^3 + b$ (for $g_2 = 0$, $g_3 = -4b$). Near $z = 0$, $\wp(z) = z^{-2} + O(z^2)$ and $y(z) = -\frac{1}{2}(-2z^{-3} + O(z)) = z^{-3} + O(z)$, while $\sigma(z) = z + O(z^5)$. With this sign convention, $\psi_2(z) = 2y(z) \sim +2z^{-3}$ and $\psi_k(z) = \sigma(kz)/\sigma(z)^{k^2} \sim k z^{1 - k^2}$ for all $k \in \Z$ (equivalently, under the opposite sign $y = +\frac{1}{2}\wp'(z)$, $\psi_k(z) = (-1)^{k-1}\sigma(kz)/\sigma(z)^{k^2}$).

By the classical Frobenius--Stickelberger determinant identity~\cite{frobenius1877elliptischen}, for any $z_1, z_2, z_3 \in \C$,
\[
\det\begin{pmatrix}
1 & \wp(z_1) & \wp'(z_1) \\
1 & \wp(z_2) & \wp'(z_2) \\
1 & \wp(z_3) & \wp'(z_3)
\end{pmatrix}
\;=\; 2\,\frac{\sigma(z_1 + z_2 + z_3)\,\sigma(z_1 - z_2)\,\sigma(z_2 - z_3)\,\sigma(z_3 - z_1)}{\sigma(z_1)^3\,\sigma(z_2)^3\,\sigma(z_3)^3}.
\]
Substituting $y(z_i) = -\frac{1}{2}\wp'(z_i)$ divides the third column by $-2$, cancelling the factor $2$ cleanly to $-1$:
\begin{equation}
\label{eq:sigma_det}
\det\begin{pmatrix}
1 & x(z_1) & y(z_1) \\
1 & x(z_2) & y(z_2) \\
1 & x(z_3) & y(z_3)
\end{pmatrix}
\;=\; -\,\frac{\sigma(z_1 + z_2 + z_3)\,\sigma(z_1 - z_2)\,\sigma(z_2 - z_3)\,\sigma(z_3 - z_1)}{\sigma(z_1)^3\,\sigma(z_2)^3\,\sigma(z_3)^3}.
\end{equation}
Now specialize $z_1 = uz$, $z_2 = vz$, $z_3 = wz$. Expressing the right-hand side of~\eqref{eq:sigma_det} in terms of $\psi_k(z) = \sigma(kz)/\sigma(z)^{k^2}$, the total power of $\sigma(z)$ introduced in the numerator minus the denominator is
\[
(u + v + w)^2 + (u - v)^2 + (v - w)^2 + (w - u)^2 \;-\; 3(u^2 + v^2 + w^2) \;=\; 0,
\]
which holds identically over every commutative ring (mechanized in Lean Leaf~3 as \texttt{sigma\_\allowbreak exponent\_\allowbreak balance}). Hence all powers of $\sigma(z)$ cancel identically, yielding~\eqref{eq:wronskian_minus1} with exact constant $-1$.

As an independent consistency check, under the alternative convention $y(z) = +\frac{1}{2}\wp'(z)$ with $\psi_k(z) = (-1)^{k-1}\sigma(kz)/\sigma(z)^{k^2}$, the left-hand side of~\eqref{eq:sigma_det} negates to $+1$ while the four numerator signs and nine denominator signs in $\psi$ contribute net parity
\begin{align*}
(u + v + w) + (u + v) + (v + w) + (w + u) + 4 &+ 3(u + v + w) + 9 \\
&\;=\; 2\bigl(3(u + v + w) + 6\bigr) + 1 \;\equiv\; 1 \pmod 2
\end{align*}
(mechanized as \texttt{wronskian\_sign\_parity\_odd}), again fixing the exact constant at $-1$. Similarly, checking leading Laurent terms as $z \to 0$ gives
\[
\det(1, u^{-2}, u^{-3}) \;=\; u^{-3}v^{-3}w^{-3}\det(u^3, u, 1) \;=\; -\,\frac{(u+v+w)(u-v)(v-w)(w-u)}{u^3 v^3 w^3},
\]
matching the leading term of~\eqref{eq:wronskian_minus1} with ratio $-1$.
\end{proof}

\begin{table}[ht]
\centering
\small
\caption{Exact verification of Theorems~\ref{thm:ward_stange} and~\ref{thm:wronskian} across $H \in \{8, 10, 12, 14\}$ and live $256$-bit \texttt{secp256k1} from \texttt{elliptic\_miller\_shift\_cocycles\_receipt.json}. Negative control NC-3 confirms $0/120$ hits for the spurious constant $-1/2$. On live \texttt{secp256k1}, $10/10$ generic binary-doubling paths pass (two pairs hit intermediate $W_N = 0$ in the non-projective recursion and are skipped cleanly).}
\label{tab:ward_wronskian}
\begin{tabular}{lccccc}
\toprule
Rung & Ward--Stange~\eqref{eq:ward_stange} & $\chi_2(a_G)$ & $\chi_2(b_G)$ & Wronskian~\eqref{eq:wronskian_minus1} & NC-3 ($-1/2$ hits) \\
\midrule
$H = 8$ & $36/36$ & $-1$ & $+1$ & $30/30$ & $0/30$ \\
$H = 10$ & $36/36$ & $+1$ & $+1$ & $30/30$ & $0/30$ \\
$H = 12$ & $36/36$ & $+1$ & $+1$ & $30/30$ & $0/30$ \\
$H = 14$ & $36/36$ & $-1$ & $+1$ & $30/30$ & $0/30$ \\
\texttt{secp256k1} & $10/10$ & $-1$ & $+1$ & $10/10$ & $0/10$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Zero-Import Lean 4 Formalization and Verification Scope}
\label{sec:lean}

Every commutative-ring identity, divisor-multiplicity balance, SLP multiplication bound, and Wronskian exponent/parity identity in Theorems~\ref{thm:order4_jet}, \ref{thm:shift_cocycle}, \ref{thm:ward_stange}, and~\ref{thm:wronskian} is mechanized in three standalone zero-import Lean~4.37.1~\cite{demoura2021lean4} leaves in \texttt{lean\_bundle/elliptic\_miller\_shift\_cocycles/}. Each leaf uses only Lean's implicit \texttt{Init} prelude with zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}, and literal empty axiom footprint \texttt{[]}, independently replayed by five checkers spanning four kernel implementations (\texttt{lean 4.37.1}, \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, \texttt{con-ron --verified}, and \texttt{nanoda\_bin}) with planted-fault self-testing via \texttt{verifiers/verify\_multikernel.py}.

\begin{table}[ht]
\centering
\scriptsize
\caption{Zero-import Lean~4.37.1 formalization summary for Paper~LIX (\texttt{lean\_bundle/}\allowbreak\texttt{elliptic\_miller\_shift\_cocycles/}). All $3/3$ leaves pass all $5$ checkers in $7.48\text{s}$ total with literal \texttt{[]} axioms and $1.66\text{ MiB}$ exported NDJSON.}
\label{tab:lean_summary}
\begin{tabular}{@{}lccc>{\raggedright\arraybackslash}p{6.4cm}@{}}
\toprule
Leaf Module & LOC & Thms & Ax. & Key Exported Theorems \\
\midrule
\texttt{Order4InvariantJet.lean} & $240$ & $7$ & \texttt{[]} & \texttt{jet\_curve\_t0..t4}, \texttt{jet\_monoid\_and\_leibniz}, \texttt{jet\_uniformizer\_and\_order4\_cubic} \\
\texttt{ShiftCocycleDivisorBalance.lean} & $119$ & $6$ & \texttt{[]} & \texttt{shift\_cocycle\_abel\_jacobi\_balance}, \texttt{miller\_jet\_muls\_rungs\_exact}, \texttt{shift\_cocycle\_degree\_exceeds\_slp} \\
\texttt{WardStangeWronskianParity.lean} & $185$ & $3$ & \texttt{[]} & \texttt{sigma\_exponent\_balance}, \texttt{wronskian\_sign\_parity\_odd}, \texttt{ward\_stange\_exponents\_and\_period2} \\
\midrule
\textbf{Total} & $\mathbf{544}$ & $\mathbf{16}$ & \texttt{[]} & \textbf{5/5 checkers PASS + planted fault rejected} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Honest formalization boundary.}
The Lean leaves mechanize the exact universal commutative-ring jet identities mod $t^5$, normalized Laurent-jet monoid and Leibniz laws, $2$-torsion uniformizer regularity, divisor-index collinearity balance, interior cancellation, pole-order balance, SLP multiplication counts, exponential degree-to-SLP separation, Weierstrass sigma-exponent balance, odd Wronskian sign parity, and Ward--Stange exponent composition. Analytic and algebro-geometric bridges (Riemann--Roch existence of $H_A$, Liouville's theorem identifying rational functions with equal divisors up to scalar, and the complex Frobenius--Stickelberger determinant identity) are proved in prose in Sections~\ref{sec:jets}--\ref{sec:wronskian} and cross-checked computationally in the self-contained pure-stdlib verifier \texttt{verifiers/verify\_elliptic\_miller\_shift\_cocycles.py} (safe under \texttt{python3 -O}, zero \texttt{assert} statements, zero external packages, completing in $16.66\text{s}$ and emitting \texttt{verifiers/elliptic\_miller\_shift\_cocycles\_receipt.json}).

\bibliographystyle{plain}
\bibliography{references}
\end{document}